\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{needspace,lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype}
\usepackage[margin=29mm,top=27mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{xcolor,titlesec,fancyhdr}
\definecolor{ink}{HTML}{173750}
\definecolor{accent}{HTML}{086B70}
\usepackage[colorlinks,urlcolor=accent,linkcolor=ink,citecolor=accent]{hyperref}
\hypersetup{pdftitle={Recovering Lie brackets from relative entropy with a minimal family of density probes},pdfauthor={Etsuo Kato}}
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{\thesection.}{.45em}{}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{accent}}{}{0pt}{}
\titlespacing*{\section}{0pt}{2.4ex plus 1ex}{1.1ex}
\titlespacing*{\subsection}{0pt}{2ex plus .6ex}{.9ex}
\newtheoremstyle{claim}{4pt}{4pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{claim}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\sffamily\bfseries\color{ink}Recovering Lie brackets from relative entropy\\[3pt]with a minimal family of density probes\par}
\vspace{1ex}
{\large Etsuo Kato}\quad{\small 4 January 2027}
\end{center}
{\color{accent}\hrule height .7pt}
\subsection{Abstract}\begingroup\small

We observe local transformations through one scalar contrast obtained by summing relative entropies for known input densities. Each channel records the transformed density on an open window and the remaining probability in one additional outcome. For analytic densities in dimension $d$, the second variation at the identity separates all local analytic vector fields precisely when the logarithmic density ratios have rank $d$ somewhere in the window. The minimum number of channels is $d+1$. Under this condition, mixed Taylor coefficients of the contrast on ordered commutator paths give the Gram matrices of arbitrary Lie words. They determine every filtered dimension and the generated Lie algebra with its marked generators. In one dimension two probes suffice, and exact Taylor coefficients through total order six decide finite dimensionality for any pair of analytic vector fields on a common interval. We prove sharpness for each fixed design in three families of probes. The first uses symmetric affine densities. The other two pair a constant density with a nonconstant affine or exponential density. The obstruction persists when all compositions of flows are available. The lower bounds combine exact polynomial rank calculations with the implicit function theorem and, for the last two families, an indefinite quadratic form. We apply the construction to relative height changes of tetration.

\textbf{\color{ink}Keywords.} Relative entropy, Fisher information, Lie brackets, density transport, finite jets.

\textbf{\color{ink}2020 Mathematics Subject Classification.} Primary 58D05. Secondary 17B66, 94A17.

\endgroup
\section{What is observed?}\label{sec:1}

Consider the relative transformation $B^{-1}\circ A$ of two local diffeomorphisms. A common left composition leaves it unchanged. We ask what can be inferred about the infinitesimal generators if observations consist solely of relative entropies of transformed densities. The available controls include composition, inverse and the choice of a small real parameter. Word labels and parameter values are known. No derivatives of the transformations themselves are requested from the observer.

There are two separate obstructions. A transformation may preserve an input density, and the norm of an individual bracket does not determine its linear relations with other brackets. We handle the first issue by the choice of densities and the second by measurements at two independently varied parameters.

The Fisher geometry of densities and its relation to volume-preserving subgroups are developed in \cite{r1,r8,r9}. Mauhart and Michor \cite{r2} realize iterated brackets by commutators of curves. Matching multiple distributions also reduces measure-preserving ambiguities in domain translation \cite{r5}.

The closest comparison is Botvinick-Greenhouse and Yang \cite[Theorem 3.1 and Corollary 3.4]{r6}. On a compact manifold they obtain generic identification of both diffeomorphisms and vector fields from $m>2d+1$ densities, and construct metrics using pushforwards and weighted divergences. Their global embedding argument uses density ratios. The sufficiency argument below uses the same differential mechanism locally. Analyticity lets us require full rank at a single point. We prove necessity by constructing a common preserving flow, obtain the minimum for infinitesimal separation, and recover bracket relations from one scalar contrast. Our $d+1$ is an existence threshold for local infinitesimal identification. It gives no threshold for identifying arbitrary finite transformations. Section~\ref{sec:6} addresses a separate minimum, the order of the Taylor data for three families of two-channel designs.

\subsection{1.1. The window experiment}

Let $U\subset\mathbb R^d$ be connected and open, $d\ge1$. Let $W$ be a nonempty connected open set with compact closure in $U$. Choose positive analytic functions (unnormalized densities) $\rho_0,\ldots,\rho_{m-1}$ on $U$, with respect to Lebesgue measure, scaled so that $b_j=\int_W\rho_j\,dx<1$. Alternatively one can first choose a relatively compact neighborhood of $\overline W$ and make the mass of each channel there less than one.

For a local diffeomorphism $R$ sufficiently close to the identity on a neighborhood of $\overline W$, assume that $R^{-1}$ is defined there with values in $U$. Use the probability law on $W\sqcup\{\partial\}$ given by
\[
 p_j^R(x)=\rho_j(R^{-1}x)|\det D R^{-1}(x)|,\qquad
 p_j^R(\partial)=1-\int_W p_j^R(x)\,dx .
\]
All masses at the extra outcome are positive after shrinking the neighborhood of the identity. The symbol $\partial$ represents all observations outside the window. No moving boundary or conditioning on remaining in $W$ is required.

Define
\[
 \Phi(R)=\sum_{j=0}^{m-1}D_{\mathrm{KL}}(p_j^R\Vert p_j^{\mathrm{id}}),\qquad
 \mathcal D(A,B)=\Phi(B^{-1}\circ A).
\]
Relative entropy uses Lebesgue measure on $W$ plus unit mass at $\partial$. The sum is also $m$ times the relative entropy of the joint law with a uniform observed channel label. Mixing the densities and discarding this label gives a different experiment. The contrast is left invariant wherever the compositions exist. The window is fixed in relative coordinates, so this formula need not agree with comparing $p_j^A$ and $p_j^B$ in one fixed output window.

\subsection{1.2. The main assertions}

\begin{theorem}\label{th:1.1}
Let $G$ be the Hessian of $\Phi$ at the identity and put
\[
 L(x)=\big(\log(\rho_j/\rho_0)(x)\big)_{1\le j<m}.
\]
Then $G$ is positive definite on the restrictions to $W$ of analytic vector fields on $U$ if and only if $\operatorname{rank}DL=d$ at some point of $W$. When this holds it separates even smooth fields on $W$ extending across $\overline W$. The minimum number of channels for which such a design exists is $d+1$.
\end{theorem}

Section~\ref{sec:2} gives the proof. Throughout, an analytic control means that $(t,x)\mapsto F_i(t)(x)$ is jointly real analytic near $\{0\}\times\overline W$.

\begin{theorem}\label{th:1.2}
Under the rank condition, let $F_1(t),\ldots,F_q(t)$ be analytic controls consisting of local diffeomorphisms through the identity with velocities $X_1,\ldots,X_q$. The Taylor data of $\mathcal D$ on pairs of their labeled commutator paths through total order $2r$ determine the kernel of evaluation of all real linear combinations of Lie words of length at most $r$ on $W$. As $r$ varies these data determine the marked generated Lie algebra up to an isomorphism preserving the induced inner product.
\end{theorem}

Section~\ref{sec:4} proves the theorem. The algebra is taken on $W$. Restriction from a common connected open domain is injective for analytic fields by the identity theorem. The conclusion specifies the abstract algebra and the images of its named generators. A reconstruction of the coordinate functions of all fields is a separate inverse problem.

For pairs on the line, Corollary~\ref{th:5.1} gives a decision from five Lie words. Theorem~\ref{th:6.1} shows why total order five cannot suffice uniformly for the probes of Section~\ref{sec:3}. Proposition~\ref{th:6.3} gives the same lower bound for two further families of designs.

\section{The kernel of the information form}\label{sec:2}

\begin{proposition}\label{th:2.1}
For a vector field $X$ set $s_j(X)=\operatorname{div}(\rho_j X)$ and $a_j(X)=\int_W s_j(X)\,dx$. Then
\[
 G(X,Y)=\sum_j\left(
 \int_W\frac{s_j(X)s_j(Y)}{\rho_j}\,dx
 +\frac{a_j(X)a_j(Y)}{1-b_j}\right).
\]
\end{proposition}

\textbf{\color{ink}Proof.} In a path $R_t=\mathrm{id}+tX+O(t^2)$ in the $C^1$ topology, the inverse has first variation $-X$. Differentiating the density gives $-s_j(X)$ on $W$ and $a_j(X)$ at $\partial$. The first variation of KL at the reference probability is zero on mass-zero variations. The second derivative on two such variations $\xi,\zeta$ is the integral of $\xi\zeta/p$, including the contribution from the extra outcome. The chain rule removes all second derivatives of the path because the probabilities have constant total mass. Positivity on the compact closure bounds the reference densities away from zero. Smooth parameter dependence on a neighborhood of that closure justifies the differentiations under the integral. $\square$

In particular, $G(X,X)=0$ if and only if all $s_j(X)$ vanish on $W$. The mass terms are necessary for the value of the metric, but they impose no additional kernel condition. Dividing by $\rho_j$ and subtracting the equation for channel zero gives the equivalent system
\[
 \operatorname{div}(\rho_0 X)=0,\qquad DL\,X=0.
\]

\textbf{\color{ink}Proof of Theorem~\ref{th:1.1}.} A $d\times d$ minor of $DL$ nonzero at one point is nonzero on a dense open subset of $W$ by analyticity. There $DL\,X=0$ implies $X=0$. Continuity suffices on the rest of the window.

Conversely let $k=\max_W\operatorname{rank}DL<d$. Select $k$ components $L_{j_1},\ldots,L_{j_k}$ with independent differentials at a point of maximal rank. Complete these to $d-1$ independent covectors there by adding differentials of linear functions $\ell_1,\ldots,\ell_{d-1-k}$. With $\Omega=dx_1\wedge\cdots\wedge dx_d$ define $X$ on $U$ by
\[
 \iota_X(\rho_0\Omega)=
 dL_{j_1}\wedge\cdots\wedge dL_{j_k}
 \wedge d\ell_1\wedge\cdots\wedge d\ell_{d-1-k}.
\]
The empty product in dimension one is the function $1$. This analytic field is nonzero at the chosen point. The right side is closed, proving $\operatorname{div}(\rho_0X)=0$. Wedging it with any $dL_j$ gives zero on $W$ since $dL_j,dL_{j_1},\ldots,dL_{j_k}$ are dependent everywhere on $W$. By the contraction identity this means $X(L_j)=0$. Thus the field is invisible. The equations extend throughout $U$ by analyticity, so its local flow preserves all the input volume forms. This last conclusion follows by differentiating the pullback of each volume form along the flow. The contrast vanishes on this flow to every order.

Since the rank is at most $m-1$, at least $d+1$ channels are necessary. Conversely take a positive analytic $\rho_0$ and $\rho_i=c_i e^{x_i}\rho_0$ for $1\le i\le d$, using sufficiently small positive normalizations. The logarithmic ratios have identity derivative. $\square$

Call a design \textbf{\color{ink}deficient} if $\operatorname{rank}DL<d$ everywhere on $W$.

\begin{proposition}\label{th:2.2}
For any deficient design, identical observations at all orders can arise from generated algebras of dimensions zero and one.
\end{proposition}

\textbf{\color{ink}Proof.} Compare a single control given by the invisible flow with a single control equal to the identity for every parameter. Every relative word in the first experiment preserves all the measures locally. Both observation tables vanish, although the two generated algebras have dimensions one and zero. The same comparison is possible with any number of additional identity controls. $\square$

\begin{remark}\label{th:2.3}
Minimality is universal over the stated class of local fields. A given finite-dimensional family may require fewer channels. Boundary conditions, such as compact support inside $W$, change the question. For example in dimension one a single channel has null direction $X=c/\rho_0$, which cannot be nonzero and compactly supported in the open interval.
\end{remark}

\section{Quantitative separation}\label{sec:3}

Let $\varrho=\sum_j\rho_j$, $\pi_j=\rho_j/\varrho$ and $\beta_j=\nabla\log\rho_j$. Write $\bar\beta=\sum_j\pi_j \beta_j$. Pointwise completion of the square yields
\[
 \sum_j\frac{s_j(X)^2}{\rho_j}
 =\varrho(\operatorname{div}X+\bar\beta\cdot X)^2+
 \varrho X^{\mathsf T}
 \left(\sum_j\pi_j(\beta_j-\bar\beta)(\beta_j-\bar\beta)^{\mathsf T}\right)X.
\]
The covariance matrix on the right is positive definite exactly where the rank condition holds pointwise. If that rank is full throughout $\overline W$, compactness and the positive continuous weights give a uniform lower bound $G(X,X)\ge \gamma\int_W |X|^2\,dx$ for some $\gamma>0$. The theorem on trivial kernel requires less.

On $W=(-a,a)$ choose $\rho_\pm=c(1\pm\lambda x)$ with $0<\lambda a<1$, $0<2ac<1$, restricting $U$ so that both are positive. For $X=f\partial_x$ the interior term is exactly
\[
 2c\int_{-a}^a\left((f')^2+
 \frac{\lambda^2 f^2}{1-\lambda^2x^2}\right)dx .
\]
The cross terms cancel. Adding the two nonnegative mass terms gives a lower bound by $2c\min(1,\lambda^2)\|f\|_{H^1(W)}^2$. An upper bound by a constant times the same squared norm follows from Cauchy–Schwarz for each $a_j$ and boundedness of the coefficients. These probes therefore give a norm equivalent to the first Sobolev norm on this interval.

\section{From ordered words to Gram matrices}\label{sec:4}

A Lie word is a letter or a bracket $[P,Q]$ of two Lie words. For a letter $i$ set $C_i(t)=F_i(t)$. For two words $P,Q$ define
\[
 C_{[P,Q]}(t)=C_Q(t)^{-1}\circ C_P(t)^{-1}\circ C_Q(t)\circ C_P(t).
\]
Write $X_P$ for the usual bracket of fields with $[X,Y]=DY\,X-DX\,Y$, and $|P|$ for the number of letters. Each fixed finite list is defined near $\overline W$ for sufficiently small parameters, since only finitely many local compositions occur.

\begin{lemma}\label{th:4.1}
One has
\[
 C_P(t)=\mathrm{id}+t^{|P|}X_P+O(t^{|P|+1})
\]
on compact subsets, also after any fixed finite number of space derivatives.
\end{lemma}

\textbf{\color{ink}Proof.} For the commutator formula \cite[Theorem 1]{r2}, check the sign with $A_s(x)=x+s^k a(s,x)$ and $B_t(x)=x+t^\ell b(t,x)$. Suppressing arguments in the increments, we have
\[
 B_t\circ A_s-A_s\circ B_t
 =t^\ell[b(t,x+s^k a)-b(t,x)]
 -s^k[a(s,x+t^\ell b)-a(s,x)].
\]
Both terms are divisible by $s^kt^\ell$. The coefficient at that bidegree is $DY\,X-DX\,Y$ for $X=a(0,\cdot)$ and $Y=b(0,\cdot)$. Left composition of both maps by $(A_s\circ B_t)^{-1}$ preserves this leading difference since the spatial derivative at zero parameters is the identity. Set $s=t$ and induct on word length. $\square$

\begin{proposition}\label{th:4.2}
For words of lengths $k,\ell$,
\[
 -\frac{1}{k!\,\ell!}\,
 \left.\partial_s^k\partial_t^\ell
 \mathcal D(C_P(s),C_Q(t))\right|_{s=t=0}=G(X_P,X_Q).
\]
\end{proposition}

\textbf{\color{ink}Proof.} The first nonconstant pure terms in $C_Q(t)^{-1}\circ C_P(s)$ are $s^kX_P$ and $-t^\ell X_Q$. Every mixed term is divisible by $s^kt^\ell$ by substitution into the inverse increment, which has a factor $t^\ell$. Its mixed coefficient at $(k,\ell)$ enters only through the first variation of $\Phi$, which vanishes. In the quadratic variation the cross term has coefficient $-G(X_P,X_Q)$. Higher variations cannot contribute because each increment contains at least $s^k$ or $t^\ell$, and a mixed term needs both. Alternatively one can expand the finitely many densities and the additional masses before integrating. All derivatives here are at the reference law. $\square$

\textbf{\color{ink}Proof of Theorem~\ref{th:1.2}.} List the finitely many formal bracket words of length at most $r$, keeping redundancies. Proposition~\ref{th:4.2} recovers their real Gram matrix $M_r$. For a coefficient vector $\alpha$,
\[
 \alpha^{\mathsf T}M_r\alpha=G\left(\sum_P \alpha_P X_P,\sum_P \alpha_P X_P\right).
\]
By Theorem~\ref{th:1.1} this vanishes precisely for a zero field on $W$. The nullspace is therefore exactly the space of linear relations, and the rank equals the filtered dimension. The kernels are compatible under inclusion of word lists. Over all lengths they give the evaluation ideal, including antisymmetry and Jacobi in the formal bracket presentation. Bracketing representatives and reducing modulo that ideal recovers the Lie product. The Gram forms descend compatibly and the labeled letters give the marked generators. $\square$

At finite order one recovers brackets whose combined length stays within the cutoff. A basis of the filtered image can be selected by any maximal positive definite principal submatrix. No truncation is claimed to determine all higher relations in general.

\section{A sixth-order decision for pairs on the line}\label{sec:5}

Lyakhov \cite[§2.2, Lemma 2 and Theorem 3]{r10} proves the length-three criterion for finite sets of polynomial vector fields in one variable with rational coefficients. His dimension bound holds for formal series over a field of characteristic zero. It therefore applies to real analytic fields on a connected interval via the injective Taylor map at an interior point. For two generators the words through length three reduce by antisymmetry to the five listed below. We include a direct proof and use this algebraic criterion to decide finite dimensionality from scalar entropy data. Section~\ref{sec:6} establishes sharpness of the observation order even when all compositions are allowed.

\begin{corollary}\label{th:5.1}
Let $X,Y$ be any two analytic control velocities on a connected open interval $J$. Choose a bounded window compactly contained in $J$ and the probes of Section~\ref{sec:3} translated to its center. From exact data form the Gram matrix of
\[
 X,\quad Y,\quad [X,Y],\quad [X,[X,Y]],\quad [Y,[X,Y]].
\]
Ranks zero through three give the exact dimension of the generated Lie algebra. Ranks four and five imply infinite dimension. Total Taylor order six suffices.
\end{corollary}

\textbf{\color{ink}Proof.} We use the order argument of Draisma \cite[Example 1.3]{r11}, also used in \cite[Lemma 2]{r10}. We count the vanishing order of the coefficient, so our order $n$ corresponds to $n-1$ in \cite{r11}. Fix an interior point of $J$. In a nonzero finite-dimensional algebra of analytic fields let $\mathcal O$ be the set of vanishing orders of nonzero fields there. Fields of distinct orders are independent, so $\mathcal O$ is finite. Recording the Taylor coefficients at the orders in $\mathcal O$ is injective, since the first nonzero coefficient of any nonzero difference is recorded. Thus the dimension is $|\mathcal O|$.

Let $\nu=\max\mathcal O$. For $n\in\mathcal O$ with $n<\nu$, the bracket of fields of orders $n,\nu$ has order $n+\nu-1$, since the product of their leading coefficients is multiplied by $\nu-n$. Maximality gives $n\le1$. Hence $\mathcal O\subseteq\{0,1,\nu\}$ and the dimension is at most three. This bound also holds for the zero algebra. For other proofs see \cite[Appendix A]{r4} and \cite[§3, Theorems 2 and 3]{r3}.

Restriction from $J$ to the observation window is an injective Lie homomorphism by analyticity and connectedness. Thus the measured Gram rank equals the dimension of the span of the five fields on $J$. If $X,Y$ are dependent or their bracket lies in their span, the span closes. Otherwise the first three words are independent. Rank three places both remaining brackets in their span, which therefore closes. The longest words have length three, so Proposition~\ref{th:4.2} gives the order bound. $\square$

\begin{example}\label{th:5.2}
For $X=\partial_x$, $Y=f\partial_x$, the five coefficients are
\[
1,\quad f,\quad f',\quad f'',\quad ff''-(f')^2.
\]
For $f=e^x$ the rank is two. For $f=x^2$ it is three. For $f=x^3$, the sharpness example of \cite[Theorem 3]{r10}, it is five, since the last term is $-3x^4$ and the first four terms span degrees zero through three. In each case the positive probe form turns this coefficient rank into the measured rank. These three cases illustrate how the same experiment separates affine, projective and infinite-dimensional behavior.
\end{example}

\subsection{Application to tetration}

Put $T_t(x)=K(x,t)$ for an interpolation jointly real analytic in $(x,t)$ near the two chosen heights. Take a bounded window with closure inside a common interval where both selected maps have nonvanishing derivative. For each selected height $i$ use
\[
 F_i(\epsilon)=T_i^{-1}\circ T_{i+\epsilon},\qquad
 X_i=\frac{\partial_t K(x,i)}{T_i'(x)}\partial_x .
\]
The inverse branch is chosen on that interval. The velocity formula follows by differentiating $T_i\circ F_i(\epsilon)=T_{i+\epsilon}$.

For normalized Kneser tetration take $\overline W\subset(e^{1/e},\infty)$ and distinct positive integer heights. Joint real analyticity follows from \cite[Theorem D]{r7}, as used in \cite{r4}. The integer iterates have positive base derivatives by induction from $T_1(x)=x$ and $T_{n+1}(x)=x^{T_n(x)}$. By \cite[Theorem 5]{r4} the algebra is infinite-dimensional on every such interval. Corollary~\ref{th:5.1} therefore predicts measured rank at least four. The general rank test is independent of this application.

\section{Sharpness of the sixth-order bound}\label{sec:6}

\begin{theorem}\label{th:6.1}
Fix any $a,c,\lambda$ satisfying the inequalities in Section~\ref{sec:3} and keep the two probes there fixed. There exist two pairs of analytic flows on a neighborhood of the window whose scalar observations agree through total degree five for every pair of labeled compositions and inverses. One pair generates a three-dimensional Lie algebra and the other an infinite-dimensional one. Together with Corollary~\ref{th:5.1} this shows that six is the least uniform order for the decision in Corollary~\ref{th:5.1} with this design.
\end{theorem}

The obstruction concerns the full composition table, including measurements beyond the Gram entries of Proposition~\ref{th:4.2}. The construction keeps endpoint jets fixed. This removes the extra outcome from the comparison and reduces the interior calculation to a finite rank problem.

\setcounter{secnumdepth}{2}
\renewcommand{\thesubsection}{\thesection\Alph{subsection}}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{accent}}{\thesubsection.}{.45em}{}
\subsection{Reduction to interior functionals}\label{sub:6A}

Change coordinate to $\lambda x$, rename it $x$, and write $I=(-\delta,\delta)$ with $\delta=\lambda a<1$. The transformed densities are $C(1\pm x)$, $C=c/\lambda$. This coordinate change preserves the laws up to relabeling and conjugates all controls. Take $X=\partial_x$, $Y=f(x)\partial_x$. For an ordinary ordered string $w=Z_1\cdots Z_n$ in $X,Y$ choose signs so that the inverse uses the parameters without negation, writing
\[
 R=\exp(-s_1 Z_1)\circ\cdots\circ\exp(-s_n Z_n),\qquad H=R^{-1}=x+u .
\]
Here $\exp(sZ)$ denotes the time-$s$ flow map of $Z$. For $n\ge1$ the coefficient of $s_1\cdots s_n$ in $u$ is
\[
 U_w=Z_1\cdots Z_n x,\qquad U_\emptyset=x,
\]
by pullback of the coordinate function. These square-free coefficients of $\Phi(R)$ through length five suffice for the entire table. Indeed any relative composition flattens into a string of flows with signed times. A derivative repeated $j$ times in one slot is the mixed derivative for $j$ consecutive copies of that flow by the addition law. Substitution of shared times or reparametrizations vanishing at zero then uses only coefficients of at most the same total degree.

Compare functions $f$ with identical jets through order four at both endpoints. For each string, every endpoint value of $H$ has the same coefficients through degree five because $U_w$ involves derivatives through order at most $n-1$. Thus all terms depending only on endpoint images agree through degree five, including the two masses and their KL contributions.

Write $\omega=1-x^2$. Up to such endpoint terms and constants, the interior KL sum divided by $2C$ is
\begin{equation}
 \int_I\left[(1+u')\log(1+u')+\frac{u^2}{2\omega}\right]dx .
 \label{eq:6.1}
\end{equation}
Indeed the terms with $\log(1\pm H)$ integrate by substitution. For the reference logarithms put $A_\pm(y)=y\pm y^2/2$. Integration by parts in
$-\frac12\sum_\pm\int_I (A_\pm(H))'\log(1\pm x)\,dx$
leaves the integrand
\[
 \frac12\left(\frac{A_+(H)}{1+x}-\frac{A_-(H)}{1-x}\right)
 =\frac{H^2-2xH}{2\omega}=\frac{u^2-x^2}{2\omega}.
\]
The first variation of the full contrast is zero by Proposition~\ref{th:2.1}. The linear term $u'$ in the first summand of \eqref{eq:6.1} also integrates to endpoint data.

Let $\Pi_k(n)$ denote the unordered partitions of the $n$ positions into $k$ nonempty blocks. In $w_\nu$ retain the positions in $\nu$ in their original order. For $2\le n\le5$ the remaining coefficient is $J_w(f)=\int_I N_w/\omega\,dx$, where
\begin{equation}
 N_w=\sum_{\pi\in\Pi_2(n)}\prod_{\nu\in\pi}U_{w_\nu}
 +\omega\sum_{k=2}^n(-1)^k(k-2)!
 \sum_{\pi\in\Pi_k(n)}\prod_{\nu\in\pi}\mathsf D_x U_{w_\nu}.
 \label{eq:6.2}
\end{equation}
Here $\mathsf D_x$ is total differentiation in $x$. The factorial is the $k$th derivative of $(1+v)\log(1+v)$ at zero with its sign removed. Each block has size at most four, so $N_w$ uses at most $f^{(4)}$. Strings without $Y$ are independent of $f$.

\subsection{An exact rank calculation}\label{sub:6B}

Treat $f_i=f^{(i)}$ as formal variables and set
\[
 \mathsf D_x=\partial_x+\sum_{i\ge0} f_{i+1}\partial_{f_i},\qquad
 E_w=\omega^5\sum_{i=0}^4(-\mathsf D_x)^i\left(\frac{\partial_{f_i}N_w}{\omega}\right).
\]
We call $E_w$ the cleared Euler–Lagrange polynomial. Both $N_w$ and $E_w$ have integer coefficients. For any variation $h$ with zero endpoint jets through order four, integration by parts gives
\begin{equation}
 dJ_w(f)[h]=\int_I h\,E_w(x,f_0,\ldots,f_8)/\omega^5\,dx .
 \label{eq:6.3}
\end{equation}

\begin{lemma}\label{th:6.2}
The $E_w$ span a space of dimension 25 over $\mathbb Q$. The following ordered basis remains linearly independent over $\mathbb R$ as functions on $I$ after substitution of $f_*=e^x+2e^{-x}$.
\end{lemma}

\begin{center}\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}cccl@{}}\toprule
\textbf{Number of Y's} & \textbf{Rows} & \textbf{Rank} & \textbf{Basis strings in order}\\\midrule
1 & 14 & 4 & \texttt{XY XXY XXXY XXXXY}\\
2 & 20 & 7 & \texttt{YY XYY XXYY XYXY YXXY XXXYY XXYXY}\\
3 & 15 & 8 & \texttt{YYY XYYY YXYY YYXY XXYYY XYXYY XYYXY YXXYY}\\
4 & 6 & 5 & \texttt{YYYY XYYYY YXYYY YYXYY YYYXY}\\
5 & 1 & 1 & \texttt{YYYYY}\\
\bottomrule\end{tabular}\end{center}

\textbf{\color{ink}Proof by exact computation.} We specify the arithmetic and a minor so the calculation can be reproduced independently. To generate \eqref{eq:6.2} start with $U_\emptyset=x$, use $U_{Xv}=\mathsf D_x U_v$, $U_{Yv}=f_0\mathsf D_x U_v$, and enumerate partitions by choosing the block containing the first position and recurring on its complement. To compute $E_w$ without fractions, for each $i=0,\ldots,4$ start at $q=\partial_{f_i}N_w$ and perform
\[
 q\gets j\omega'q-\omega\mathsf D_x q\quad(j=1,\ldots,i).
\]
Add $\omega^{4-i}q$ to the result. This recurrence differentiates a numerator over $\omega^j$ with a minus sign.

For each row group in the table, enumerate strings by increasing length and then lexicographically with $X<Y$. Use the monomial coefficients of $E_w$ as a row. Scanning in order, subtract the earlier normalized pivot rows to clear their pivot columns. Discard zero remainders and normalize each new row at its first nonzero monomial in ascending lexicographic exponent order $(x,f_0,\ldots,f_8)$. The surviving labels are exactly the last column above. The choice of monomial order does not change which rows increase the span. Each occurrence of $Y$ supplies one jet factor in \eqref{eq:6.2}, and total differentiation preserves jet degree. Thus $E_w$ is homogeneous of jet degree $j-1$ for a string with $j$ occurrences of $Y$. The five groups lie in distinct homogeneous components, so their ranks add to 25.

For the lower bound form the polynomials
\[
 S_w(x,z)=z^4 E_w\big(x,(z+2(-1)^i z^{-1})_{i=0}^8\big).
\]
The factor clears all negative powers since the jet degree is at most four. In the displayed basis order use columns $[x^i z^j]S_w$ with the following exponents, read across each row and then down.
\[
\begin{array}{c|l}
i & j\\ \hline
0&0,1,2,3,4,5,6,7\\
1&1,2,3,4,5,6\\
2&1,2,3,4,6\\
3&1,2,3,4\\
4&2,3
\end{array}
\]
The determinant of this integer matrix is $22$ modulo $101$. The supplementary file \texttt{Lie-Probes-check.py} verifies both the rational pivots and the determinant. Thus the selected polynomials are independent over $\mathbb R$. Substitution $z=e^x$ is injective on real polynomials in $x,z$ as functions on $I$. Indeed a vanishing exponential polynomial extends to all real $x$, and division by the highest exponential followed by $x\to+\infty$ forces its leading polynomial to vanish. Induction finishes the argument. The common factor $e^{4x}$ never vanishes. $\square$

\textbf{\color{ink}Independent check from the densities.} For $\eta=\pm1$ start with $d_\emptyset=1+\eta x$ and use $d_{Zv}=\mathsf D_x(g_Z d_v)$, where $g_X=1$ and $g_Y=f_0$. This is the density response divided by $C$, since pushing forward by the negative-time flow differentiates a density $p$ to $(g_Zp)'$. In the full KL expansion the linear density term cancels against the extra outcome, whose higher terms depend only on endpoint images. For each partition into $k\ge2$ blocks, the interior contribution divided by $2C$ is therefore
\[
 \frac12\sum_{\eta=\pm1}\frac{(-1)^k(k-2)!}{(1+\eta x)^{k-1}}
 \prod_{\nu\in\pi}d_{w_\nu}.
\]
Here $d$ depends on $\eta$. The script sums these terms, clears the denominator by $2\omega^4$, then takes the Euler–Lagrange derivative of the original rational expression with denominator accounted for. After scaling that derivative by $2\omega^8$, the result equals $2\omega^3 E_w$ for each of the 56 strings. This check bypasses \eqref{eq:6.1}.

\subsection{Equal data on a nonconstant curve}\label{sub:6C}

\textbf{\color{ink}Proof of Theorem~\ref{th:6.1}.} Consider the real polynomial space
\[
 V=(\delta^2-x^2)^5\mathbb R[x].
\]
On $f_*+V$ each $J_w$ differs from a fixed linear combination of the 25 basis functionals by a constant depending on $w$. Indeed the formal polynomial relations of Lemma~\ref{th:6.2} imply the corresponding differential relations by \eqref{eq:6.3}. Integrate along the segment from $f_*$ to the chosen function. In particular no assumption about the maximal numerical rank of the unrestricted data map is needed.

At $f_*$ the 25 differentials are independent on $V$. Otherwise some nonzero linear combination $g$ of the specialized basis functions divided by $\omega^5$ would satisfy
\[
 \int_I (\delta^2-x^2)^5 g(x)p(x)\,dx=0
 \quad\text{for every polynomial }p.
\]
Uniform approximation of the continuous $g$ on $[-\delta,\delta]$ by polynomials gives a zero weighted integral of $g^2$, contradicting Lemma~\ref{th:6.2}.

Choose 25 directions in $V$ giving an invertible differential matrix and adjoin a twenty-sixth independent direction. On this finite-dimensional affine slice the 25 basis functionals are polynomial in the parameters. The implicit function theorem gives a one-dimensional local level set through $f_*$. Choose another point $f_*+p$ there. The polynomial $p\in V$ is nonzero and nonconstant. By the reduction in Section~\ref{sub:6A} and the preceding level-set argument all observations through order five coincide.

For $f_*$ the coefficients $1,e^x,e^{-x}$ span a bracket-closed space generated by the two controls, since differentiation yields $f_*'$. For $f_*+p$, two consecutive derivatives of orders above $\deg p$ recover both exponentials by linear combinations. Bracketing with $X$ realizes these derivatives. Subtraction now gives $p$ as well. The four functions $1,e^x,e^{-x},p$ are independent. The dimension bound in Corollary~\ref{th:5.1} forces infinite dimension. Conjugating back proves the claim. $\square$

\Needspace{13\baselineskip}
\subsection{A constant probe paired with an affine or exponential probe}\label{sub:6D}

\begin{proposition}\label{th:6.3}
Let $I=(x_-,x_+)$ be a bounded open interval. Fix a constant density $c_0>0$ and a second density of either form
\[
 \alpha+\beta x\quad(\beta\ne0),\qquad
 c_1e^{\lambda x}\quad(c_1>0,\ \lambda\ne0).
\]
Assume positivity near $\overline I$ and mass below one on $I$ for each channel. The five-word test decides finite dimensionality for any analytic pair on a neighborhood of $\overline I$. Six is the least uniform total order for this decision even with the full scalar composition table. Through order five a three-dimensional pair of flows and an infinite-dimensional pair can have identical data.
\end{proposition}

\textbf{\color{ink}Normalization.} Use the new coordinate $\xi=(\alpha+\beta x)/c_0-1$ or $\xi=\lambda x+\log(c_1/c_0)$, respectively. Both densities acquire the same factor $1/|\xi'|$. The pairs become $c,c(1+\xi)$ and $c,ce^\xi$, where $c=c_0/|\xi'|$. These changes preserve masses and the extra outcome. Conjugating the controls transports the two laws in every comparison by the same bijection, preserving KL and the Lie algebra, including for decreasing coordinates. Indeed, for the coordinate map $S(x)=\xi$ and $\widetilde R=S\circ R\circ S^{-1}$, the transformed law on the image window satisfies $\widetilde p_j^{\widetilde R}=S_*p_j^R$ with $S(\partial)=\partial$. The pushforward of vector fields preserves brackets and the conjugacy leaves every time parameter unchanged.

Rename the transformed coordinate and interval $x$ and $I$. Work with the normalized pairs and
\[
 V=((x-x_-)(x_+-x))^5\mathbb R[x].
\]
Put $v=H'-1$, $\psi(v)=(1+v)\log(1+v)-v$. For a channel $c\,a(x)$ let $\mathsf A'=a$. Modulo endpoint terms, its interior KL integrand divided by $c$ is
\[
 a(H)\psi(v)-a(H)+\mathsf A(H)(\log a)'(x).
\]
Indeed $a(H)H'\log a(H)$ and $a(H)H'$ integrate to endpoint terms, and the reference logarithm is integrated by parts. Summing and dropping constants independent of $H$ gives the two reduced integrands
\begin{equation}
 L_{\rm aff}=(2+x+u)\psi(v)+\frac{u^2}{2(1+x)},\qquad
 L_{\rm exp}=(1+e^{x+u})\psi(v).
 \label{eq:6.4}
\end{equation}
Take $\omega=1+x$ and $1$, respectively. In the exponential case use $y=e^x$ as a formal variable and include $y\partial_y$ in $\mathsf D_x$. Define $N_w$ by extracting the square-free coefficient from $\omega L$, and $J_w,E_w$ as before. Since both integrands start at degree two, only jets through order four enter $N_w$.

\begin{lemma}\label{th:6.4}
For the normalized affine and exponential cases in \eqref{eq:6.4}, the respective formal ranks of the cleared polynomials $E_w$ are 28 and 14. In the ordered bases of Appendix~\ref{app:A} replace the row indexed by $\mathtt{YXXXY}$ by the cleared derivative of the corresponding functional with real parameter $\tau$
\[
\begin{aligned}
 M_{\rm aff}&=10\tau J_{\mathtt{XYY}}-15\tau J_{\mathtt{YXY}}
             +8J_{\mathtt{XXXYY}}-15J_{\mathtt{XXYXY}}+5J_{\mathtt{YXXXY}},\\
 M_{\rm exp}&=3\tau J_{\mathtt{YY}}+(1-6\tau)J_{\mathtt{YXY}}-3J_{\mathtt{YXXY}}+2J_{\mathtt{YXXXY}}.
\end{aligned}
\]
With $E$ extended linearly from $J_w\mapsto E_w$, we have
\begin{equation}
 E(M)=\sigma\omega^5(f_4-\tau f_2),\qquad
 \sigma_{\rm aff}=-15,\quad \sigma_{\rm exp}=6 .
 \label{eq:6.5}
\end{equation}
For the other $m=27$ or $13$ rows put $f_j=k^j(z+(-1)^j z^{-1})$ and multiply by $z^4$. Their coefficient vectors in $x,y,z$ are independent for all but finitely many complex frequencies $k$.
\end{lemma}

\textbf{\color{ink}Proof.} The coefficients of $J_{\mathtt{YXXXY}}$ are $5$ and $2$, respectively, so the replacement is invertible for every $\tau$. Appendix~\ref{app:A} verifies the bases, identities and nonzero minors. $\square$

\textbf{\color{ink}Proof of Proposition~\ref{th:6.3}.} Both log ratios have nonzero derivative. Theorem~\ref{th:1.2} and the five-word argument of Corollary~\ref{th:5.1} therefore give the upper bound. For the lower bound, apply Section~\ref{sub:6A} to $f_*+V$. We need a level set of the $m$ retained functionals on which the last functional takes its initial value again.

Now take $k=i\kappa$ with $\kappa>0$ chosen so that the minor in Lemma~\ref{th:6.4} does not vanish at $i\kappa$, $z=e^{i\kappa x}$ and $\tau=-\kappa^2$. The base function is $f_*=2\cos(\kappa x)$. After substitution, a monomial $x^a y^b z^j$ becomes $x^a e^{(b+ij\kappa)x}$. The exponents $b+ij\kappa$ are distinct for distinct pairs $(b,j)$. Exponentials with these exponents are independent over polynomials in $x$. Indeed, to isolate one term, apply a product of operators $(d/dx-\mu)^N$ over the other exponents $\mu$, with $N$ greater than all polynomial degrees. Each factor acts invertibly on the polynomial coefficient of the retained exponential. Thus the $m$ remaining functions are independent, and the weighted approximation argument in Section~\ref{sub:6C} gives $m$ independent differentials on $V$.

\textbf{\color{ink}The missing constraint.} Equation \eqref{eq:6.5} gives $dM(f_*)=0$. Every string in $M$ contains exactly two occurrences of $Y$, so $M$ is homogeneous quadratic in $f$. Since the linear term at $f_*$ vanishes, integration by parts gives exactly
\[
 M(f_*+h)-M(f_*)=\frac{\sigma}{2}B_\kappa(h),\qquad
 B_\kappa(h)=\int_I\big((h'')^2-\kappa^2(h')^2\big)\,dx,\quad h\in V .
\]
This explains the choice of a trigonometric base. At $e^x+2e^{-x}$ with $\tau=1$ the form would be $\int_I((h^{\prime\prime})^2+(h^\prime)^2)\,dx$, forcing $h=0$ if $M$ were unchanged.

Fix any $(m+1)$-dimensional subspace of $V$. The ratio $\|h''\|_2/\|h'\|_2$ is bounded there for $h\ne0$, since $\|h'\|_2$ is a norm. Choose $\kappa$ above this bound and outside the exceptional set. By rank–nullity this subspace intersects the common kernel of the $m$ differentials in at least one dimension. Thus the kernel contains a direction $h_-$ with $B_\kappa(h_-)<0$. It also contains a direction $h_+$ with positive value. To see this, subdivide $I$ into finitely many intervals of lengths at most $\epsilon<1/\kappa$ and require $h'$ to vanish at every left endpoint. These and the kernel conditions are finitely many homogeneous linear constraints on the infinite-dimensional $V$. For any nonzero solution, integration and Cauchy–Schwarz on each interval give $\|h'\|_2\le\epsilon\|h''\|_2$, as required. The opposite signs imply independence.

Adjoin $h_-,h_+$ to $m$ directions giving an invertible differential matrix for the retained functionals. In this $(m+2)$-dimensional slice the implicit function theorem parametrizes their common level set by
\[
 f_*+s h_-+t h_++O(s^2+t^2).
\]
Here the chart is injective near zero and the remainder is in the chosen finite-dimensional slice. On each sufficiently small parameter circle centered at zero the difference in $M$ has opposite signs on the two positive coordinate axes. Continuity on the intervening arc supplies a distinct point $f_*+p$ with all constraints unchanged. Integration of the formal row relations as in Section~\ref{sub:6C} now gives equality of all the required data.

Finally $1,\cos(\kappa x),\sin(\kappa x)$ span the three-dimensional algebra at $f_*$. For $f_*+p$, two consecutive derivatives above the polynomial degree recover both trigonometric functions, giving $p$ by subtraction. The nonzero polynomial $p\in V$ is nonconstant, hence independent of the three bounded functions by analytic continuation to the real line. Corollary~\ref{th:5.1} again forces infinite dimension. $\square$

\section{Scope and questions}\label{sec:7}

The Gram data use only the second variation at the identity. Any smooth contrast stationary there with the same Hessian after normalization gives the same Gram data. Those data alone neither characterize KL nor determine dual connections. Higher coefficients of the full observation table can contain additional information. Left invariance does not imply conjugation invariance.

Theorem~\ref{th:6.1} and Proposition~\ref{th:6.3} concern the summed scalar KL table for one fixed design at a time, with Taylor data taken at zero control times. It remains open whether some other separating two-channel analytic design lowers the uniform order, and whether allowing more channels in the same scalar sum can do so. The proofs do not apply to a table augmented by separate channel readings or by measurements at nonzero base times. Individual pairs may be decided earlier. For instance, rank two for the first three words already proves closure when the generators are independent. The exact rank test may be poorly conditioned near a rank drop. Quantitative separation of positive Gram eigenvalues and finite-sample recovery under noise remain separate questions.

\textbf{\color{ink}Reproducibility.} Both supplementary scripts use Python 3.10 or later and SymPy (tested with Python 3.12.16 and SymPy 1.14.0). Run \texttt{python Lie-Probes-check.py}. For Lemma~\ref{th:6.2} it compares the partition, lifted and direct density calculations for all 56 strings. For Lemma~\ref{th:6.4} it compares the lifted and direct density calculations for both additional families and verifies \eqref{eq:6.5}. It checks rational pivot labels and integer minors for all three normalized designs.

Run \texttt{python Lie-Probes-audit.py} for a separate implementation of Lemma~\ref{th:6.4}. It recursively differentiates the logarithm of the density, uses rational elimination and computes the two determinants modulo 101. Neither script requires the manuscript or the other script for its default checks. The audit accepts optional arguments to compare the tables and all 112 polynomials. Both scripts retain their checks under Python optimization.

\appendix
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{Appendix \thesection.}{.45em}{}
\section{Exact verification of Lemma \texorpdfstring{\ref{th:6.4}}{6.4}}\label{app:A}

We compute the coefficients by a second method, which also checks \eqref{eq:6.2}. Write $g$ for the coefficient of a field and use the operator
\[
 \mathcal L_g=g(x+u)\partial_u+(1+v)g'(x+u)\partial_v .
\]
Postcomposition of $H$ by the flow of the field changes $(H,H')$ at velocity $(g(H),H'g'(H))$. Thus $N_w$ is obtained by applying $\mathcal L_{g_1}\cdots\mathcal L_{g_n}$ to $\omega L$ and setting $u=v=0$, keeping the reference $x$ fixed. The same rule applies to $L=\psi(v)+u^2/(2\omega)$ in Section~\ref{sub:6A}. For clarity, if $\Theta_{ab}$ denotes the $(a,b)$ mixed derivative of the current expression at zero, prefixing $Y$ gives
\[
 \sum_{i=0}^a\binom ai
 \big[f_i \Theta_{a-i+1,b}+f_{i+1}(\Theta_{a-i,b+1}+b\Theta_{a-i,b})\big].
\]
Prefixing $X$ gives $\Theta_{a+1,b}$. Derivatives through total order five suffice. The script computes the cleared derivative equivalently by starting with $q=\partial_{f_4}N_w$ and updating
\[
 q\gets \omega^j\partial_{f_{4-j}}N_w+j\omega'q-\omega\mathsf D_x q
 \quad(j=1,\ldots,4).
\]
This is the nested evaluation of the alternating sum in Section~\ref{sub:6B}.

Rational elimination as in Lemma~\ref{th:6.2} gives the following ordered bases. A dash indicates an empty group.

\begin{center}\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{.49\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}@{}}\toprule
\textbf{Y count} & \textbf{Affine} & \textbf{Exponential}\\\midrule
1 & \texttt{XY XXY XXXY XXXXY} & —\\
2 & \texttt{YY XYY YXY XXYY XYXY YXXY XXXYY XXYXY YXXXY} & \texttt{YY YXY YXXY YXXXY}\\
3 & \texttt{YYY XYYY YXYY YYXY XXYYY XYXYY XYYXY YXXYY YXYXY} & \texttt{YYY YXYY YYXY YXXYY YXYXY}\\
4 & \texttt{YYYY XYYYY YXYYY YYXYY YYYXY} & \texttt{YYYY YXYYY YYXYY YYYXY}\\
5 & \texttt{YYYYY} & \texttt{YYYYY}\\
\bottomrule\end{tabular}\end{center}

The group ranks are $(4,9,9,5,1)$ and $(0,4,5,4,1)$. To check \eqref{eq:6.5}, form the indicated linear combinations of the cleared rows. At $\tau=0$ they give $\sigma\omega^5 f_4$, and at $\tau=1$ they give $\sigma\omega^5(f_4-f_2)$. These two evaluations suffice since both sides are affine in $\tau$.

Set aside the $\mathtt{YXXXY}$ row in each ordered basis. After the substitution of Lemma~\ref{th:6.4}, the following columns give nonzero minors as polynomials in $k$. For each displayed pair $(a,b)$ take the coefficients of $x^a y^b z^j$ in the indicated order.

\begin{center}\small\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcl@{}}\toprule
\textbf{Design} & \textbf{$(a,b)$} & \textbf{Exponents $j$}\\\midrule
Affine & $(0,0)$ & 0,1,2,3,4,5,6,7\\
Affine & $(1,0)$ & 1,2,3,4,5,6,7\\
Affine & $(2,0)$ & 1,2,3,4,5,6\\
Affine & $(3,0)$ & 2,3,4,6\\
Affine & $(4,0)$ & 2,3\\
Exponential & $(0,0)$ & 0,1,2,3,4,7\\
Exponential & $(0,1)$ & 1,2,3,4,5,6,7\\
\bottomrule\end{tabular}\end{center}

At $k=2$ the respective determinants are $92$ and $34$ modulo $101$. This evaluation tests polynomial nonvanishing only. Each determinant is therefore a nonzero polynomial in $k$ and has at most finitely many complex zeros. This proves Lemma~\ref{th:6.4}.

\textbf{\color{ink}Direct density check.} The script also computes all 112 cleared derivatives in these two cases independently of \eqref{eq:6.4}. After removing $c$, the initial profiles are $a=1,1+x,e^x$. Start with $d_\emptyset=a$ and use the density recursion in Section~\ref{sub:6B}. A partition into $j\ge2$ blocks contributes
\[
 (-1)^j(j-2)!\,a^{1-j}\prod_{\nu\in\pi}d_{w_\nu}.
\]
For the exponential channel write $d_w=e^x b_w$. Then $b_\emptyset=1$ and $b_{Zw}=(\mathsf D_x+1)(g_Z b_w)$, leaving just one factor $e^x$ in each product after division. For the affine channel $\omega^4$ clears every denominator. As in Section~\ref{sub:6B}, the extra outcome contributes only endpoint terms after cancellation of the linear variation. For each string the Euler–Lagrange derivative of the sum over both channels and all partitions, multiplied by $\omega^8$, is exactly $\omega^3 E_w$. The factor two in Section~\ref{sub:6B} came from dividing the symmetric KL sum by $2C$ instead of $C$.

\begingroup\small
\Needspace{38\baselineskip}

\endgroup
\section*{AI use disclosure}\small

ChatGPT (GPT-6.3 Astra), including Codex, was used for the original research, proofs, related-work searches, drafting and revision. Claude Opus 5.6 reviewed earlier drafts and suggested the short proof of the dimension bound in Corollary~\ref{th:5.1}. It supplied numerical evidence for the order-five obstruction and proposed the two additional designs, their Euler–Lagrange identities and the indefinite quadratic form argument. ChatGPT with Codex developed the endpoint reduction and the proof of Theorem~\ref{th:6.1}, completed the proof for the additional designs, and wrote both verification scripts. The audit uses an independent calculation by the same AI system.

\end{document}